\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,pdftitle={Random coin tossing at critical bias and renewal pinning at the second-moment boundary},pdfauthor={Ian D'Ambrosio}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\ind}{\mathbf 1}
\title[Random coin tossing and renewal pinning]{Random coin tossing at critical bias and renewal pinning at the second-moment boundary}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}

\date{December 28, 2026}
\begin{document}
\begin{abstract}
We answer three questions of Levin, Pemantle and Peres (2001) about
coin tosses with a bias at hidden renewal times. Their conditional
exponential moment test is not necessary for absolute continuity.
One infinite record identifies the bias whenever its law is singular
to fair tossing. At an interior critical bias, both equivalence and
singularity occur, even for the same decay exponent of the renewal mass.
The singular example also gives strong disorder without a critical-point
shift in renewal pinning. This counterexample to Berger's Conjecture 4.9
concerns the boundary point only. The two disorder thresholds coincide,
as Rubtsov also reports. For two renewals with the same gap law
$K(n)\sim c n^{-1-\alpha}$ and $2\alpha<1$, we find examples with equal
quenched and annealed critical points despite a transient intersection,
contrary to an expectation of Alexander and Berger.
\end{abstract}
\maketitle

\section{What one record reveals}
An observer sees a sequence of signs but does not know when the coin
changes. Can the observer distinguish the sequence from fair tosses?
If so, can the observer also recover the bias? The distinction matters:
a separate test against each proposed bias need not give a single rule
that works for all biases.

Let $\tau$ start at zero and have independent gaps with common
probability law $K$ on the positive integers. Write $\tau_j$ for its
$j$th renewal time, with $\tau_0=0$. Given $\tau$, toss
independent coins $Y_i\in\{-1,1\}$ at times $i\ge0$. Their means are
$\theta$ on $\tau$ and zero elsewhere. Write $\mu_\theta$ for the law
of the signs alone, for $-1\le\theta\le1$. Put
\[
 u_n=\PP(n\in\tau),\qquad U=\sum_{n\ge1}u_n^2,\qquad
 \theta_c=\sup\{\theta\in[0,1]:\mu_\theta\ll\mu_0\}.
\]
Thus $U$ counts the expected number of positive times shared by two
independent copies. To see why two copies enter, omit the independent
initial sign. The likelihood of the next two signs relative to fair tosses is
\[
 \E_\tau\prod_{i\in\tau\cap[1,2]}(1+\theta Y_i)
 =1+\theta(u_1Y_1+u_2Y_2)+\theta^2u_1^2Y_1Y_2.
\]
The last coefficient uses two successive gaps of length one. Squaring
and averaging over fair signs keeps only matching sets of indices.
For $n$ signs the second moment is therefore
$\E(1+\theta^2)^{|\tau\cap\tau'\cap[1,n]|}$, where $\tau'$ is an
independent copy. Levin, Pemantle and Peres attribute the square-sum
test to Harris and Keane \cite{HK}. In particular, finite $U$ gives
absolute continuity for small biases and hence $\theta_c>0$
\cite[Theorem B]{LPP}.
Conditioning on one copy gives a finer test.

Levin, Pemantle and Peres \cite[pp.~45--46 of the preprint]{LPP} ask:
\begin{quote}
Recall that $\Delta$ and $\Delta'$ denote two independent and identically
distributed renewal processes, and $u_n=P[\Delta_n=1]$. The distribution
of the sequence of coin tosses, when a coin with bias $\theta$ is used at
renewal times, is denoted by $\mu_\theta$.
\begin{enumerate}
\item Is the quenched moment generating function criterion in Lemma 7.1
sharp? That is, does $E[r^{\sum_{n=0}^\infty\Delta_n\Delta'_n}\mid\Delta]=\infty$
for some $r<1+\theta^2$ imply that $\mu_\theta\perp\mu_0$?
\item Does $\mu_{\theta_1}\perp\mu_0$ imply that
$\mu_{\theta_1}\perp\mu_{\theta_2}$ for all $\theta_2\ne\theta_1$?
\item For renewal sequences exhibiting a phase transition at a critical
parameter $\theta_c$, is $\mu_{\theta_c}\perp\mu_0$?
\end{enumerate}
\end{quote}

\begin{theorem}[Random coin tossing]\label{coins}
The answers are no, yes, and not always.
\begin{enumerate}
\item For some $K$, $0<\theta<1$ and $1<r<1+\theta^2$,
\[
 \mu_\theta\sim\mu_0,\qquad
 \E_{\tau'}r^{|\tau\cap\tau'|}=\infty\quad\text{for almost every }\tau.
\]
\item For each $K$ there is one Borel function $T$ of the record such that
for every $\theta\in[-1,1]$, almost surely under $\mu_\theta$,
\[
 T=\begin{cases}\theta&\text{if }\mu_\theta\perp\mu_0,\\
 *&\text{otherwise}.\end{cases}
\]
Here $*$ is a fixed symbol outside $[-1,1]$. In particular every bias
singular to fair tossing is singular to every other bias.
\item For $\gamma>1/2$ arbitrarily close to $1/2$ there are two laws $K$
with $u_n\asymp n^{-\gamma}$ and $0<\theta_c<1$.
One gives $\mu_{\theta_c}\sim\mu_0$ and the other gives
$\mu_{\theta_c}\perp\mu_0$, each at its own critical bias.
\end{enumerate}
\end{theorem}

Here and below $\asymp$ means bounds in both directions by positive
constant factors. The proof of identification weakens the observed bias
by replacing signs independently with fair tosses. When $\theta_c>0$,
the supremum of replacement probabilities that preserve singularity
determines the magnitude of a detectable bias.

For $U=\infty$ and nonnegative biases, Levin, Pemantle and Peres
\cite[Theorem 1.2]{LPP} already give an estimator.
Marcondes and Peixoto \cite{MP} also study bias estimation at hidden
renewal times. Part~2 uses singularity itself as the condition for
recovery. We make no claim of priority for the results of this paper.

There is a discrepancy with the March 2006 preprint of Bose,
Gangopadhyay and Goswami \cite[Theorem 2]{BGG}. For constant bias
$\theta>0$, their printed condition for absolute continuity reads
$U<1+\theta^{-2}$. The sum starts at one. At $\theta=U^{-1/2}$
this says $U<1+U$, yet Theorem~\ref{extinction} gives singularity
in our example. The preprint omits the proof. Starting the sum at
zero instead gives $1+U<1+\theta^{-2}$, precisely the strict
second moment test. Indeed, expanding the squared likelihood after
averaging over the signs gives $\sum_{k\ge0}(\theta^2 U)^k$ in the
limit, excluding time zero. Each of the $k$ successive positive
gaps between selected common renewals contributes a sum $U$.
Divergence alone does not imply singularity. We have not checked
the wording in the 2007 journal version.

The singular example requires a different idea. At $\theta^2 U=1$ the
second moment on the entire initial interval diverges. Instead we keep
only signs between $N$ and $2N$. Their likelihood retains a positive
variance as $N$ grows. To exclude a variance carried by rare events,
we bound the third moment. Three renewals can share contacts in pairs
for long stretches. We sum each stretch exactly before estimating the
cost of a change of pair. The same estimate controls pinning when one
renewal itself supplies the random environment.

\subsection{A random reward at each contact}
Replace the coin likelihood factors by independent copies $R_i$ of a
nonnegative variable $R$ of mean one. Write
\[
 W_n=\E_\tau\prod_{i\in\tau\cap[1,n]}R_i,\qquad
 Z_n(h)=\E_\tau\left[\ind_{\{n\in\tau\}}
             \prod_{i\in\tau\cap[1,n]} e^h R_i\right].
\]
We use the martingale approach to pinning studied by Lacoin \cite{Lacoin}.
The first quantity is a nonnegative martingale in the rewards, with
limit $W_\infty$. The second requires a contact at $n$ and pays an
extra factor $e^h$ at each contact. Put $v=\E(R-1)^2$.

For disordered pinning take $K(n)=L(n)n^{-1-\alpha}$ with $\alpha>0$
and $L$ slowly varying and eventually positive. Let the $\omega_i$ be
independent copies of a nonconstant integrable real variable. Take
\[
 \lambda(\beta)=\log\E e^{\beta\omega_1},\qquad
 D=\{\beta\ge0:\lambda(\beta)<\infty\},\qquad
 R_i=e^{\beta\omega_i-\lambda(\beta)}\quad(\beta\in D).
\]
Define the free energy and the critical field shift by
\[
 F_\beta(h)=\lim_{n\to\infty}\frac1n\E\log Z_n(h),\qquad
 \Delta(\beta)=\inf\{h:F_\beta(h)>0\}.
\]
The original field is $h-\lambda(\beta)$. Averaging before taking the
logarithm gives the annealed critical field $h_c^a=-\lambda(\beta)$.
Thus the quenched critical field is $h_c=h_c^a+\Delta$.
Berger \cite[Conjecture 4.9]{Berger} writes:
\begin{quote}
If $\alpha\ne 0$, then strong disorder, i.e. $W_\infty^{\beta,\omega}=0$,
implies very strong disorder, i.e. $h_c(\beta)>h_c^a(\beta)$.
In particular, we have $\bar\beta_c=\beta_c$.
\end{quote}
We take the two thresholds to be the infima in $D$ of the strong and
very strong disorder sets, respectively, with $\inf\varnothing=\infty$.
The pointwise assertion fails, but the threshold assertion holds.
We set $vU=0$ for constant rewards, even if $U=\infty$.

Our examples use the Sibuya gap law, defined by
\begin{equation}\label{sibuya}
 \sum_{n\ge1} K(n)z^n=1-(1-z)^\alpha,\qquad
 \alpha=(1-\delta)/2,\qquad 0<\delta<1.
\end{equation}
\begin{theorem}[Critical field shift]\label{shift}
For every $\beta\in D$ with $\beta>0$,
\[
 \Delta(\beta)>0\quad\Longleftrightarrow\quad
 W_\infty=0\text{ almost surely and }vU>1.
\]
The two thresholds coincide. For \eqref{sibuya} with $\delta$ sufficiently
small, strong disorder holds without a shift at the common threshold.
This occurs for symmetric signs at $\tanh\beta=1/\sqrt U$ and for
standard Gaussian disorder at $e^{\beta^2}=1+1/U$.
\end{theorem}

Rubtsov's Theorem~2 \cite{Rubtsov} already states the off-boundary
implication under weaker moment assumptions on the rewards.
His Corollary~4 states the shift implication. Under his assumption (7)
with $U<\infty$, the discussion that follows deduces equality of the thresholds.
The examples concern precisely the excluded equality $vU=1$.
For signs, $R_i=1+\omega_i\tanh\beta$, so the same martingale occurs
in the coin problem.

\begin{theorem}[Extinction at equality]\label{extinction}
Fix $C_0<\infty$. For \eqref{sibuya} with $\delta>0$ sufficiently small
depending on $C_0$, suppose $R\ge0$ has mean one, $v=1/U$,
$\E R^3<\infty$ and $|\E(R-1)^3|\le C_0v^{3/2}$.
Then $W_\infty=0$ almost surely, although
$\sup_{n\ge1}\E Z_n(0)^2<\infty$.
\end{theorem}

\subsection{A second renewal as the environment}
Let $\sigma$ be a renewal independent of $\tau$, with $n$th renewal
time $\sigma_n$ and $\sigma_0=0$. Now only common contacts earn rewards.
Following Alexander and Berger \cite[(1.8)--(1.10)]{AB}, set
\[
 Z_n^\sigma(b)=\E_\tau\left[\ind_{\{\sigma_n\in\tau\}}
     \exp\left(b\sum_{j=1}^n\ind_{\{\sigma_j\in\tau\}}\right)\right],
 \qquad b\ge0.
\]
Write $\mathcal F(b)$ and $\mathcal F_{\rm ann}(b)$ for the limits of
$n^{-1}\E_\sigma\log Z_n^\sigma(b)$ and $n^{-1}\log\E_\sigma Z_n^\sigma(b)$.
These rates count time in environment renewals, not in calendar units.
Let $b_c$ and $b_{\rm ann}$ be the infima of rewards giving positive
rates in the respective models.

For gap masses of indices $-1-\alpha$ and $-1-\widetilde\alpha$,
Alexander and Berger write after Theorem 2.1 of \cite{AB}:
\begin{quote}
Note that $\alpha^*>1/2$ is equivalent to
$\alpha+\frac32\widetilde\alpha<1$. We suspect that this condition can be removed in (2.2).
\end{quote}
Removing it predicts $b_c>b_{\rm ann}$ whenever $\widetilde\alpha>0$
and $\alpha+\widetilde\alpha<1$. Equal exponents close to $1/2$ from
below give a counterexample.

\begin{theorem}[Pinning on a renewal]\label{pair}
Let both gap laws be \eqref{sibuya} with $\delta>0$ sufficiently small.
The intersection is transient, yet
\[
 b_c=b_{\rm ann}=\log(1+1/U)>0,\qquad
 \mathcal F(b_c+h)\asymp\mathcal F_{\rm ann}(b_c+h)
 \asymp h^{\alpha/(1-2\alpha)}\quad(h\downarrow0).
\]
\end{theorem}
Together with \cite[Theorem 2.2]{AB}, this shows that the two leading
gap asymptotics do not determine whether the critical points agree.

\subsection{Related results and order of proof}
Jin \cite{Jin} claims that extinction implies a shift for Gaussian
disorder with $K(n)=n^{-5/4}/\zeta(5/4)$. He also claims uniform
integrability through the second-moment boundary. His argument also
uses tests under a planted renewal and summable fractional moments.
Theorem~\ref{shift}
gives the implication for this law away from equality. It does not
decide survival at equality for that law. Our examples use a different
gap distribution and exponents close to $1/2$ rather than $1/4$.
Rubtsov \cite[Theorem 3 and its proof]{Rubtsov} treats the wider class
$K(n)\sim c n^{-1-\alpha}$ with $c>0$ and $0<\alpha<2/5$.
He reports uniform integrability even for $v$ slightly above $1/U$,
with a margin depending only on the gap law. Thus the restriction on
the exponent in our extinction examples matters.

This earlier work also bears on the third coin question. For these
power laws, suppose $0<\theta_c<1$. Take a fair sign $J$ and put
$\theta=\tanh\sigma$. The normalized exponential reward is $1+\theta J$.
Rubtsov's condition (13) holds with any $0<s<\alpha$, and
$\sigma_c=\operatorname{arctanh}\theta_c$ is finite.
His Corollary~3(ii) asserts survival at this point, which implies equivalence
by the coin dichotomy. In particular, for $u_n\asymp n^{-\gamma}$,
$3/5<\gamma<1$, and $\max_{n\ge1}u_n>2^{\gamma-1}$, the second moment
bound and \cite[Theorem 1.1]{LPP} ensure an interior transition.
Section~\ref{coinproof} gives equivalence for $\gamma$ arbitrarily
close to $1/2$ as well as singularity at the same exponent.

For directed polymers, Junk and Lacoin \cite[Theorem 2.1]{JL} prove
coincidence of the thresholds under a positive tail exponent assumption
on the walk. Their disorder depends on both time and position.

Chen and Wei \cite[Theorem 1.1]{CW} study the conditional tail of the
first positive intersection of two renewals in the transient case.
Their recurrent limit theorem \cite[Theorem 1.2]{CW} assumes Condition~A.
Here we need to control repeated intersections in the transient case,
since the reward depends on their total number.

Section~\ref{windows} proves extinction by observing a distant interval.
Section~\ref{pairproof} uses the same estimates to compare the two free
energies. Section~\ref{horizon} turns extinction above the second-moment
boundary into a test on finitely many observations. Section~\ref{shiftproof}
uses repeated tests to prove a shift. Section~\ref{coinproof} uses the
stability of a strict finite test to rule out singularity at one critical
bias. The distant interval gives the opposite example.

\section{What remains visible far from the origin}\label{windows}
We prove Theorem~\ref{extinction}. First we explain why it suffices to
detect fluctuations in a distant interval. This step needs no tail
assumption on the gaps. The alternative between extinction and
$L^1$ convergence also appears in Rubtsov \cite[Proposition 1]{Rubtsov}.

\begin{lemma}\label{projection}
If $\E W_\infty>0$, then $W_n\to W_\infty$ in $L^1$ and
\[
 D_N:=\E_\tau\prod_{i\in\tau\cap[N,2N]}R_i\longrightarrow1
 \quad\text{in }L^1.
\]
\end{lemma}
\begin{proof}
Write $m=\E W_\infty$ and $J=\min(\tau\cap(n,\infty))$. Set
$A_j=\E_\tau[\ind_{\{J=j\}}\prod_{i\in\tau\cap[1,n]}R_i]$.
For $k>n$, the terms with $J\le k$ give
\[
 W_k\ge\sum_{n<j\le k} A_j R_j W_{k-j}^{(j)},
\]
where the superscript starts the process afresh with rewards after $j$.
Fatou's lemma gives $W_\infty\ge\sum_{j>n}A_jR_jW_\infty^{(j)}$.
The right side has expectation $m$ by independence and
$\sum_{j>n} A_j=W_n$. Thus equality holds. Conditioning on rewards
through $n$ gives $\E[W_\infty\mid R_1,\ldots,R_n]=mW_n$.
For $m>0$ this gives uniform integrability and hence $L^1$ convergence.
In particular $m=1$, since $\E W_n=1$ for every $n$.
Conditioning $W_{2N}-W_{N-1}$ on the window rewards gives $D_N-1$,
so the second assertion follows by contraction.
\end{proof}

\subsection{Two renewals at equality}
From now on in this section assume \eqref{sibuya}, $0<\delta\le1/8$,
$\gamma=1-\alpha=(1+\delta)/2$ and $v=1/U$. Constants $c,C$ in the
estimates below are positive and independent of $\delta$ and $N$ unless
specified otherwise. The renewal generating function is $(1-z)^{-\alpha}$.
Binomial expansion gives
\[
 u_n=\prod_{j=1}^n(1-\gamma/j)\asymp n^{-\gamma},\qquad
 K(n)=\frac\alpha n\prod_{j=1}^{n-1}(1-\alpha/j)\asymp n^{-1-\alpha}.
\]
Indeed the first factors stay above $7/16$ or equal it. For subsequent
factors the logarithmic errors after linearization are bounded by $C/j^2$.
Since $\sum_{j\le n}1/j-\log n$ converges, both ratios to the indicated
powers have positive limits. In particular $U\asymp1/\delta$.

At a selected common renewal the factor is $v$, since the reward
second moment is $1+v$. Thus successive selected times have gap weights
\[
 k_j=v u_j^2\quad(j\ge1),\qquad G_t=\sum_{\ell\ge0} k^{*\ell}(t),
\]
where the zeroth convolution is unit mass at zero. Keep the exact weights:
$\sum k_j=1$, so $G_t$ is a renewal probability. A constant factor loss
per gap can destroy this property.

\begin{lemma}\label{runs}
For independent gaps of law $k$ with partial sums $S_\ell$,
\[
 \PP(S_\ell\le N/2)\ge1/2\quad(0\le\ell\le cN^\delta),\qquad
 \sum_{t=0}^N G_t\asymp N^\delta.
\]
\end{lemma}
\begin{proof}
For one gap $X$, summing $k_j\asymp\delta j^{-1-\delta}$ by integral
comparison gives $\PP(X>N)\asymp N^{-\delta}$ and hence
$\E(X\wedge N)\le C N^{1-\delta}$. Truncating each gap at $N$ preserves
the event $S_\ell>N/2$. Markov's inequality bounds its probability by
$2C\ell N^{-\delta}$. This proves the first assertion and the lower
bound after summing over $\ell$. For the upper bound sum
$\PP(S_\ell\le N)\le(1-cN^{-\delta})^\ell$.
\end{proof}

\subsection{Three renewals and changes of pair}
Take three independent copies of $\tau$, called lines. At each integer
in $[N,2N]$ select nothing, a pair of lines, or all three lines.
Require each selected line to renew at that time. Multiply the probability
of all requirements by $v$ per pair and $w$ per triple. Let $M_N(w)$
sum these weights, including one for the empty selection.

\begin{lemma}\label{switch}
Fix $C_0\ge0$. For all sufficiently small $\delta>0$ and
$0\le w\le C_0v^{3/2}$, $M_N(w)$ is bounded uniformly in $N$ and $\delta$.
\end{lemma}
\begin{proof}
On each line multiply $u_j$ over the gaps between requirements, starting
at zero. Unselected renewals remain unrestricted. Group consecutive
occurrences of the same pair in the list of selections into a run.
Each triple forms its own group. Given the first time of a run, all
extensions ending $t$ units later have total additional weight $G_t$.

After a group ends at $y$, the three last required times are
$y,y,y-d$, in some order. The lag $d$ is zero after a triple.
A new pair at $y+s$ must use the lagging line if $d>0$.
For example, changing from lines $1,2$ to $2,3$ leaves line 1 at $y$.
Thus the next group has the following weight and final lag:
\[
\begin{array}{c|c|c}
 &\text{weight}&\text{lag}\\ \hline
 \text{pair with extension }t & v u_s u_{s+d}G_t & s+t\\
 \text{triple} & w u_s^2 u_{s+d} & 0
\end{array}
\]
These formulas also hold after a triple. There are at most three pair choices.

Weight the final lag by $f(d)=(1+d)^{-a}$ with $a=1/4$.
Sum over $s\ge1$ and $t\ge0$, ignoring the right edge of the window.
By Lemma~\ref{runs}, the range $t\le s$ and the ranges
$2^js<t\le2^{j+1}s$ for $j\ge0$ give
\[
 \sum_{t\ge0}G_t f(s+t)\le C s^{\delta-a}
 \left(1+\sum_{j\ge0}2^{j(\delta-a)}\right)\le C' s^{\delta-a}.
\]
The weighted pair sum is at most
\[
 Cv\sum_{s\ge1}s^{-\gamma+\delta-a}(s+d)^{-\gamma}\le C'v f(d).
\]
For $s\le d$ the first exponent is $-3/4+\delta/2$, so this part costs
at most $Cv d^{-\gamma+1/4+\delta/2}=Cv d^{-a}$.
For $s>d$ the combined exponent is $-1-a$, also covering $d=0$.
The triple sum is at most $CwU(1+d)^{-\gamma}\le CC_0\sqrt v f(d)$.
Choose $\delta$ small enough that the combined bound is $f(d)/2$.

For the first group start at zero with lag zero and restrict $s\ge N$.
The same pair sum now costs at most $CvN^{-a}$ and the triple sum
at most $Cw N^{1-3\gamma}\le CwN^{-a}$.
Induction gives a total weight with terminal factor $f$ of at most
$C(v+w)N^{-a}2^{1-r}$ for $r\ge1$ groups.
In the actual window the terminal lag is at most $2N$. Removing its
factor costs at most $(1+2N)^a$, only once. Summing over $r$ proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{extinction}]
In $\E D_N^2$ expand $1+v$ at every common contact. Grouping nonempty
selections by their first time gives
\[
 \E(D_N-1)^2=\sum_{i=N}^{2N}v u_i^2\sum_{t=0}^{2N-i}G_t\ge cv
\]
for $N\ge2$. Indeed $i\le3N/2$ gives a lower bound of order
$vN^{1-2\gamma+\delta}=v$ by Lemma~\ref{runs}.
In $\E D_N^3$ a site shared by three lines contributes
$1+3v+\E(R-1)^3$. Thus $\E D_N^3\le M_N(|\E(R-1)^3|)$.
Lemma~\ref{switch} bounds $\E|D_N-1|^3$ uniformly. Since
\[
 (\E|D_N-1|^2)^2\le \E|D_N-1|\,\E|D_N-1|^3,
\]
the windows cannot converge to one in $L^1$ for fixed $\delta$.
Lemma~\ref{projection} gives extinction.

For the constrained second moment expand only before $n$. Both lines
must renew at $n$, so the final factor is $1+v$ instead of $v$.
Hence $\E Z_n(0)^2=(1+v)G_n/v\le(1+v)/v$ for $n\ge1$.
\end{proof}

\section{Pinning on a transient intersection}\label{pairproof}
We prove Theorem~\ref{pair}. Fix $\delta$ small enough for
Lemma~\ref{switch} with $C_0=1$ and for $v=1/U<1$. Constants can now
depend on $\delta$. Since $U<\infty$, the two renewals have only finitely
many common points almost surely. To obtain the quenched lower bound,
we find intervals with many possible common contacts. We join these
contacts directly, without requiring a contact at every interval boundary.

\subsection{The annealed rate}
Requiring a contact at $\sigma_n$ splits the weight up to $\sigma_{n+m}$
into a product of two partition functions on independent blocks of gaps.
Thus both $\E_\sigma\log Z_n^\sigma(b)$ and $\log\E_\sigma Z_n^\sigma(b)$
are superadditive in $n$. Also
\[
 c\sigma_n^{-\gamma}\le u_{\sigma_n}\le Z_n^\sigma(b)\le e^{bn}.
\]
For $0<r<\alpha$, subadditivity of the $r$th power and Jensen's inequality
give
\[
 \E\log\sigma_n\le r^{-1}\log(n\E\sigma_1^r)=O(\log(n+1)).
\]
Both rates therefore exist and lie in $[0,b]$: division into blocks of
any fixed size and a bounded remainder gives the supremum of the normalized
expectations for the first rate and of the normalized log means for the second.

Put $a_j=\E_\sigma u_{\sigma_j}$ and $A(z)=\sum_{j\ge1}a_jz^j$.
Counting the positive common contacts gives $A(1)=U$. We claim
\[
 a_j\asymp j^{-\gamma/\alpha}=j^{-1-\kappa},\qquad
 \kappa=\delta/\alpha\in(0,1).
\]
Indeed $a_j\asymp\E\sigma_j^{-\gamma}$. Scaling the gamma integral gives
\[
 \Gamma(\gamma)\E\sigma_j^{-\gamma}
 =\int_0^\infty t^{\gamma-1}\big[1-(1-e^{-t})^\alpha\big]^j\,dt.
\]
On $t\ge1$ the bracket to power $j$ is at most $e^{-jt}$ since
$\sigma_j\ge j$. On $0<t<1$ it is at most $e^{-cjt^\alpha}$.
The substitution $x=jt^\alpha$ gives the upper bound. On
$0<t<(2j)^{-1/\alpha}$ it is at least $1-jt^\alpha\ge1/2$,
which gives the lower bound.

Write $q=e^b-1$. Expand each reward before the endpoint as
$1+q\ind_{\{\sigma_j\in\tau\}}$. For any list of selected indices,
the probability of all required renewals factors over successive physical
distances. Averaging over the disjoint sets of environment gaps replaces
each factor by $a_j$ for the corresponding index difference $j$.
The mandatory endpoint pays $e^b$, not $q$. Hence for $0<z<1$,
\[
 \sum_{n\ge1} z^n\E_\sigma Z_n^\sigma(b)
 =e^b A(z)\sum_{k\ge0}(qA(z))^k.
\]
At $z=e^{-t}$ the left side converges for $t>\mathcal F_{\rm ann}(b)$
and diverges for $t<\mathcal F_{\rm ann}(b)$ by the rate limit.
Thus the rate vanishes for $qU\le1$. Otherwise it is the unique positive
root of $qA(e^{-t})=1$. This gives $b_{\rm ann}=\log(1+v)$.
As $t\downarrow0$,
\[
 U-A(e^{-t})\asymp t\sum_{j\le1/t}j^{-\kappa}
                  +\sum_{j>1/t}j^{-1-\kappa}\asymp t^\kappa.
\]
At $b=b_{\rm ann}+h$ we have $U-1/q\asymp h$ as $h\downarrow0$.
Consequently $\mathcal F(b)\le\mathcal F_{\rm ann}(b)\asymp h^{1/\kappa}$
by Jensen's inequality.

\subsection{Many contacts in a fixed window}
Fix a large integer $N$. For $I=[N,2N]$ expand
\[
 H_N(\sigma)=\E_\tau\prod_{i\in I\cap\sigma\cap\tau}(1+v).
\]
A nonempty selected set $i_1<\cdots<i_r$ in $I\cap\sigma$ contributes
$v^r u_{i_1}\prod_{k=2}^r u_{i_k-i_{k-1}}$.
Let $B_N$ sum the terms with $r\ge cN^\delta/2$, where $c$ is from
Lemma~\ref{runs}. Averaging the first selected point over $\sigma$
gives $v u_{i_1}^2$. Each further gap has weight $k_j=v u_j^2$.
Restrict $i_1$ to $[N,3N/2]$ and $r-1$ to $[cN^\delta/2,cN^\delta]$.
For each such count the remaining gaps fit with probability at least
$1/2$ by Lemma~\ref{runs}. Hence
\[
 \E_\sigma B_N\ge c' N^\delta\sum_{N\le i\le3N/2}v u_i^2\ge a>0.
\]
To square $H_N$, use the two pairs $(\sigma,\tau)$ and $(\sigma,\tau')$.
Selecting both at the same site costs $v^2$ and requires all three lines.
Thus $\E_\sigma B_N^2\le\E_\sigma H_N^2\le M_N(v^2)\le C$ by
Lemma~\ref{switch}, since $v^2\le v^{3/2}$. Cauchy--Schwarz on
$\{B_N\ge a/2\}$ gives $\PP(B_N\ge a/2)\ge a^2/(4C)=:p$.

\subsection{Joining the windows}
Take $n=\lceil L N^\alpha\rceil$. Since $\PP(\sigma_1>2N)\ge c'N^{-\alpha}$,
the probability that all $n$ gaps are at most $2N$ is at most $e^{-c'L}$.
Fix $L$ large enough that this is at most $p/2$. Divide $mn$ environment
gaps into $m$ blocks of $n$ gaps. Write $S_j$ for the physical length
of block $j$. Start local time at zero in each block. Call the block
good if $S_j>2N$ and its local $B_N\ge a/2$. Its own gaps decide this
event since the window ends strictly before the block ends when $S_j>2N$.
The probability is at least $p/2$ by subtraction, without independence
between the length and the window weight.

Let $g$ count the good blocks. Choose one selected set from $B_N$ in
each good block and none elsewhere. Append $\sigma_{mn}$ as the final
contact. Let $i_k$ be the first local time in the $k$th chosen set.
Let $l_k$ be the distance to that point from the previous set's last
point, starting at zero. Let $l_{g+1}$ be the remaining distance to
the endpoint. If the sets contain $r$ points in total, the ratio of
the global summand to the product of the local summands is exactly
\[
 e^b(q/v)^r u_{l_{g+1}}\prod_{k=1}^g\frac{u_{l_k}}{u_{i_k}}.
\]
Indeed all gaps internal to a set stay unchanged. At $b=b_{\rm ann}+h$,
$q/v\ge e^h$ and $r\ge gcN^\delta/2$. Moreover
\[
 u_{i_k}\le C N^{-\gamma},\qquad
 u_l\ge c' N^{-\gamma}(1+l/N)^{-\gamma}\quad(l\ge1).
\]
The powers of $N$ cancel except at the final endpoint.

For good block indices $j_1<\cdots<j_g$, put $j_0=1$, $j_{g+1}=m$.
Then $l_k\le\sum_{j=j_{k-1}}^{j_k}S_j$. Each block occurs in at most
two such sums. Using $1+\sum x_j\le\prod(1+x_j)$ for $x_j\ge0$ bounds
all distance costs independently of the selected sets. Distinct tuples
give distinct global selections. Summing the local weights now gives
\[
 Z_{mn}^\sigma(b)\ge c' N^{-\gamma}
 (c_1 e^{c_2 hN^\delta})^g\prod_{j=1}^m(1+S_j/N)^{-2\gamma}.
\]
When $g=0$ only the endpoint remains and the same bound applies.

For $t\ge1$, the gap generating function gives
\[
 (1-e^{-1})\PP(S_j>tN)\le\E[1-e^{-S_j/(tN)}]
 \le n(tN)^{-\alpha}\le C t^{-\alpha}.
\]
Integration against $dt/(1+t)$ bounds $2\gamma\E\log(1+S_j/N)$ by
a constant $C_1$ independent of $N$. Choose $D_0$ so large that
$(p/2)(\log c_1+c_2D_0)\ge C_1+1$. Set $N=\lceil(D_0/h)^{1/\delta}\rceil$.
Taking expected logs and using $\E g\ge mp/2$ gives a lower bound
$m+\log c'-\gamma\log N$. Divide by $mn$ and let $m\to\infty$.
Thus $\mathcal F(b)\ge1/n\asymp h^{\alpha/\delta}$ for small $h>0$.
This proves Theorem~\ref{pair}. For the comparison with
\cite[Theorem 2.2]{AB}, both exponents are positive and sum to less
than one. Both slowly varying factors tend to positive constants.
That theorem gives strict inequality with these same prescribed asymptotics,
without requiring identical gap laws.

\section{A test on a finite record}\label{horizon}
Return to arbitrary recurrent gaps and nonnegative independent rewards
of the same law with mean one. Write $Z_n=Z_n(0)$ and $P$ for the
background law of independent, identically distributed observations.
Each $R_i$ is the same
function of observation $i$. Under the alternative $Q$, draw $\tau$
and independently sample the observations given $\tau$, changing the
single-site density relative to background to $R_i$ at positive renewals.
On the first $n$ observations the density is $W_n$. Requiring also
$n\in\tau$ gives the subprobability density $Z_n$.

For coins with $|\theta|<1$, the following dichotomy is due to Levin, Pemantle and
Peres \cite[Proposition 3.2]{LPP}.
If $W_n\to0$ under $P$ almost surely, then $Q\perp P$. Indeed
$Q(W_n\le\epsilon)\le\epsilon$, so the event of convergence to zero
has $Q$-probability zero. Otherwise Lemma~\ref{projection} gives
$Q=W_\infty P$ by agreement on cylinders. For strictly positive rewards
this gives equivalence: changing finitely many rewards multiplies all
$W_n$ by factors bounded above and away from zero. The event of convergence
to zero therefore has probability zero or one by the tail law.

\subsection{Why a finite test must succeed}
The argument of Rubtsov \cite[Lemma 7]{Rubtsov} gives the following
test, including for arbitrary recurrent gaps and unbounded rewards.
We follow his Proposition~3 and Lemma~6 for the forecasts, their
recursion, the variance truncation, the truncated quadratic and the
stopping times. Repeating stopped blocks gives \eqref{repeat}.
We combine it with the drift bound \eqref{drift} to deduce uniform integrability.

\begin{lemma}\label{finite}
If $vU>1$ and $W_\infty=0$ almost surely, then for each $q>1$ there is
an $m\ge1$ with $\E_P Z_m^q>1$, possibly infinite.
\end{lemma}
\begin{proof}
Suppose instead that $\E_P Z_n^q\le1$ for all $n\ge1$. By Jensen's
inequality we can reduce $q$ to at most two. Write $\mathcal F_n$ for
the observations through $n$. First, for every stopping time $1\le T\le m$,
\begin{equation}\label{repeat}
 \E_P Z_T^q\le1.
\end{equation}
Repeat the rule $k$ times on fresh observations. The stopped blocks
are independent with the same law under $P$. Indeed, on $\{T=i\}$ the
rule uses only the first $i$ observations. The sequence after $i$ is
independent of this stopped record and has the original law.
For each realization with total length $n$, their constrained masses
have product at most $Z_n$: require renewals at the specified joins.
Thus $(\E_P Z_T^q)^k\le\sum_{n=1}^{km}\E_P Z_n^q\le km$.
Take $k$th roots and let $k\to\infty$.

We compare $W_n$ to forecasts of contacts at the next $H$ sites.
Set $f_{n,j}=\E_P[Z_{n+j}\mid\mathcal F_n]$ for $j\ge1$. Integrating
out future rewards gives $0\le f_{n,j}\le W_n$. With $B=f_{n,1}$
and $a=B(R_{n+1}-1)$, regeneration at $n+1$ gives
\[
 W_{n+1}=W_n+a,\qquad f_{n+1,j}=f_{n,j+1}+u_j a.
\]
Indeed only paths that renew at $n+1$ change their weight, and their
probability of returning $j$ steps later is $u_j$.

Shifting the list of forecasts loses its first square $B^2$. The new
observation adds more than this in expectation. To keep this comparison
valid for large jumps, choose $H,M\ge1$ by monotone convergence so that
\[
 \eta=\left(\sum_{j=1}^H u_j^2\right)
 \E_P[(R-1)^2\ind_{\{|R-1|\le M\}}]-1>0.
\]
For a level $L>1$, set $D_L=(2+M)L$ and
$\phi(x)=x^2-(x-D_L)_+^2$ for $x\ge0$. This function grows linearly
above $D_L$. For $0\le x\le L$ and $x+t\ge0$, its remainder
$r(x,t)=\phi(x+t)-\phi(x)-2xt$ satisfies
\[
 \min(t^2,L|t|)\le r(x,t)\le 2(2+M)\min(t^2,L|t|).
\]
In fact it equals $t^2$ up to $t=D_L-x$ and
$(D_L-x)(2t-D_L+x)$ thereafter.

Put $V_n=\sum_{j=1}^H\phi(f_{n,j})$. On $W_n<L$ we claim
\begin{equation}\label{drift}
 \E_P[V_{n+1}-V_n\mid\mathcal F_n]\ge
 c\,\E_P[\phi(W_{n+1})-\phi(W_n)\mid\mathcal F_n]
\end{equation}
with $c>0$ independent of $L$. The linear terms have conditional mean
zero. The shift alone loses at most $B^2$. On $|R_{n+1}-1|\le M$ all
remainders are quadratic. On this event the forecast remainders contribute
$(1+\eta)B^2$ in conditional expectation, while the $W$ remainder
contributes at most $M^2 B^2$. On the complement choose one $j\le H$
with $u_j>0$. The displayed remainder bounds give
\[
 r(f_{n,j+1},u_j a)\ge\frac{u_j^2}{2(2+M)}r(W_n,a).
\]
Taking $c=\min(\eta/M^2,u_j^2/[2(2+M)])$ proves \eqref{drift}.

Stop at $T=\min(k,\inf\{n:W_n\ge L\})$ for $k\ge1$.
Summing \eqref{drift} on $\{T>n\}$ yields
$c(\E_P\phi(W_T)-1)\le\E_P V_T$.
Splitting over $T$ gives $f_{T,j}=\E_P[Z_{T+j}\mid\mathcal F_T]$.
Since $T+j$ is a bounded stopping time, \eqref{repeat} and Jensen's
inequality bound $\E_P f_{T,j}^q$ by one. Now
$\phi(x)\le2D_L^{2-q}x^q$, so $\E_P\phi(W_T)\le1+C L^{2-q}$.
On $x\ge L$ we have $\phi(x)\ge Lx$. The event $\{W_k\ge L\}$ implies
$W_T\ge L$, even when the crossing overshoots $L$. Enlarge the event
first and then use $\E_P[W_k\mid\mathcal F_T]=W_T$ to get
\[
 \E_P[W_k\ind_{\{W_k\ge L\}}]\le\E_P[W_T\ind_{\{W_T\ge L\}}]
 \le L^{-1}+C L^{1-q}.
\]
This proves uniform integrability, contradicting extinction.
\end{proof}

\subsection{What a successful test detects}
The repeated trials here and their use in the fractional moment
estimate follow Rubtsov \cite[Lemma 7 and Proposition 4]{Rubtsov}.
\begin{lemma}\label{tilt}
If $\E_P Z_m^q>1$ for $q>1$, there are $I,J>0$ with
$J<(1-1/q)I$ and events $E_k$ on $km$ observations such that for all
large $k$,
\[
 P(E_k)\le e^{-kI},\qquad Q(E_k,\,m,2m,\ldots,km\in\tau)\ge e^{-kJ}.
\]
Here the second probability includes the hidden renewal process.
\end{lemma}
\begin{proof}
Restrict to $A=\{1/M\le Z_m\le M\}$ with
$C=\E_P[Z_m^q\ind_A]>1$. Use density $Z_m^q\ind_A/C$ relative to
$P$ on each block. Let $b$ be the mean of $\log Z_m$ under this law.
Jensen's inequality applied there to $C Z_m^{-q}$ and $C Z_m^{1-q}$
gives $I_0=qb-\log C\ge0$ and $J_0=(q-1)b-\log C\ge0$.
Indeed their means are $P(A)$ and $\E_P[Z_m\ind_A]\le1$.
Since $(1-1/q)I_0-J_0=(\log C)/q$, choose $s>0$ so that
$I=I_0-s>0$ and $J=J_0+s<(1-1/q)I$.

Require $A$ in every block and the average log mass within $s/(2q)$
of $b$. This event $E_k$ has tilted probability at least $1/2$ for
large $k$ by the law of large numbers. On it the product background
density relative to the tilt is at most $e^{-k(I_0-s/2)}$.
The constrained density relative to the tilt is the product of the
$C Z_m^{1-q}$ by regeneration, hence at least $e^{-k(J_0+s/2)}$.
Integration gives both bounds.
\end{proof}

\begin{lemma}\label{scan}
Let $\rho=\limsup_{N\to\infty}\log(\sum_{j=0}^N u_j)/\log N$.
If $\E_P Z_m^q>1$ for some $m\ge1$ and $q>1$ with $1-1/q\le\rho$,
then $Q\perp P$.
\end{lemma}
\begin{proof}
Choose $t>1/I$ and $\epsilon>0$ with $tJ<\rho-2\epsilon$ using
Lemma~\ref{tilt}. Set $k=\lceil t\log N\rceil$. Look for $E_k$ on the
next $km$ sites after any integer start from zero through $N$.
Under $P$ the success probability is at most $(N+1)e^{-kI}\to0$.

Take a subsequence with $\sum_{j=0}^N u_j\ge N^{\rho-\epsilon}$.
For a gap $X$, the renewal series gives
\[
 (1-\E e^{-X/N})^{-1}=\sum_{j\ge0}u_j e^{-j/N}
 \ge e^{-1}N^{\rho-\epsilon}.
\]
For $l=\lfloor N^{\rho-2\epsilon}\rfloor$ the $l$th renewal time
$\tau_l$ therefore exceeds $N$ with probability at most
$l(1-\E e^{-X/N})/(1-e^{-1})=o(1)$.

Under $Q$ try starts at renewal indices $0,km,2km,\ldots$ for
$\lfloor l/(km)\rfloor$ trials, without conditioning on arrival by $N$.
Each trial uses at most $km$ gaps because each gap is at least one.
Assign the observations in each gap to that gap, including its right
endpoint but not its left. The resulting blocks of gaps and observations
are independent. Thus the probability of no success is at most
$\exp(-\lfloor l/(km)\rfloor e^{-kJ})\to0$.
When $\tau_l\le N$, any success implies success of the observable scan.
Pass to a further subsequence with summable errors under both laws.
Eventual success separates them.
\end{proof}

\section{When extinction shifts the critical field}\label{shiftproof}

The scan in Section~\ref{horizon} can do more than distinguish two laws.
We need its errors to be small enough to sum over all possible endpoints.
Under the planted law, a path with few contacts gives few trials. But
such a path must make a long jump to hit a prescribed endpoint.

\subsection{Free energy}
For every $\eta>0$ and all sufficiently large $n$ we have
\[
 c_\eta n^{-1-\alpha-\eta}\le K(n)\le C_\eta n^{-1-\alpha+\eta}.
\]
Indeed, iterate $2^{-\eta}\le L(\lfloor n/2\rfloor)/L(n)\le2^\eta$
until the argument enters a fixed finite interval $[M,2M)$ of positivity.
For a measurable slowly varying function the same ratio limit follows
as follows. For any $d>0$, the set of $x\in[y,4y]$ where
$|\log L(x)-\log L(y)|>d$ has length $o(y)$ by bounded convergence
after setting $x=ty$. The intervals for $y=n$ and $y=\lfloor n/2\rfloor$
overlap in length comparable to $n$. A common good point bounds the
log difference by $2d$.

Write $a_n=\E\log Z_n(h)$. For $u_n>0$ a fixed path gives a finite
lower bound, and Jensen gives $a_n\le n\max(h,0)$. Forcing a contact
at the join gives $a_{m+n}\ge a_m+a_n$. Fix $\ell$ with $K(j)>0$ for
$j\ge\ell$. For each admissible $m$, write $n=km+r$ with
$\ell\le r<\ell+m$ for all large $n$. Thus
\[
 F_\beta(h)=\sup_{m\ge1:\,u_m>0}a_m/m.
\]
One jump gives $a_n\ge\log K(n)+h+\E\log R$, so the rate is nonnegative.
It vanishes for $h\le0$ and is positive for large $h$ by taking $m=\ell$.
It is nondecreasing and $1$-Lipschitz since there are at most $n$ contacts.

\subsection{Two reasons for zero shift}
Suppose $P(W_\infty>0)>0$. Choose $c,p>0$ so that
$P(W_n\ge2c)\ge2p$ for all large $n$. Fix $0<b<d<\min(1,\alpha)$
and set $r=\lfloor n^b\rfloor$. Removing paths with fewer than $r$
positive contacts through $n$ costs in expectation at most
\[
 \Pr(\tau_r>n)\le n^{-d}r\E_\tau\tau_1^d=o(1),
\]
by subadditivity and the polynomial bounds. With probability at least
$p$ the remaining mass exceeds or equals $c$ for large $n$.
Let $W_n(h)$ include the factor $e^h$ at each positive contact.
For $h>0$ it is then at least $ce^{hr}$ on this event. Everywhere it
is at least $\Pr(\tau_1>n)\ge K(n+1)$. Hence
$\E\log W_n(h)\ge phr-O(\log n)$.
After the last contact $i\le n$ (possibly zero), replace the tail
probability by $K(n+\ell-i)\ge c' (n+\ell)^{-C}$. This gives
\[
 Z_{n+\ell}(h)\ge c'(n+\ell)^{-C}e^h R_{n+\ell} W_n(h).
\]
Its expected logarithm is eventually positive. Thus $\Delta=0$.
The same proof with $R=1$ gives the annealed assertion.

If $vU<1$, two independent paths give $\E W_n^2\le\sum_{j\ge0}(vU)^j$:
expand $1+v$ at each common contact and sum over successive selected
gaps, each with weight $vu_i^2$ at length $i$. Thus $\E W_\infty=1$.
At $vU=1$ we instead use continuity of the critical field.
The function $(t,x)\mapsto F_t(x+\lambda(t))$ is jointly convex by
H\"older's inequality on paths before taking expected logs and limits.
Its zero set is convex by nonnegativity. This set is the hypograph of
$h_c(t)$, so the finite function $h_c$ is concave.
At equality $2\beta\in D$, hence $h_c$ and $\lambda$ are continuous
at $\beta>0$. Moreover $\log(1+v(t))=\lambda(2t)-2\lambda(t)$
increases strictly wherever finite. In the interior this follows from
strict increase of $\lambda'$ for nonconstant disorder. At finite
endpoints use dominated convergence from below with majorant
$1+e^{2t\omega_1}$ at the endpoint $t$. Thus $\Delta$ vanishes below
$\beta$ and by continuity at $\beta$ too.

\subsection{A summable fractional moment}
Assume now that $W_\infty=0$ almost surely and $vU>1$. Write $Z_n=Z_n(0)$.
Choose $1/(1+\alpha)<s<1$ and $\eta,\epsilon>0$ so small that
\[
 s[1+\alpha-\eta-(3+\alpha)\epsilon]>1.
\]
Take $A>1/(1-s)$ and then $q>1$ with $(A+2)(1-1/q)<\epsilon/2$.
Lemmas~\ref{finite} and~\ref{tilt} give fixed $m,I,J$ and tests $E_k$.
Set $k=\lceil(A+2)\log n/I\rceil$. Let $B$ denote a success on any
interval of $km$ consecutive observations in $[1,n]$. For large $n$,
$P(B)\le ne^{-kI}\le n^{-A}$. Since $\E_P Z_n=u_n\le1$, H\"older gives
\[
 \E_P[Z_n^s\ind_B]\le n^{-A(1-s)}.
\]
On the complement we estimate $\E_P[Z_n\ind_{B^c}]=Q(n\in\tau,B^c)$.
Put $r=\lfloor n^\epsilon\rfloor$. If $\tau_j=n$ for $j\le r$, one
of the $j$ gaps is at least $n/j$. Given the other gaps, its length
is prescribed. Thus
\[
 \sum_{j=1}^r Q(\tau_j=n)\le C\sum_{j=1}^r j(n/j)^{-1-\alpha+\eta}
 \le C' n^{-1-\alpha+\eta+(3+\alpha)\epsilon}.
\]
For later arrivals divide the first $r$ gaps into $\lfloor r/(km)\rfloor$
full groups of $km$ gaps, ignoring the remainder. Test the first $km$
sites after each group starts. They lie within the group since gaps
are positive. Under $Q$ these trials are independent by regeneration,
and each succeeds with probability at least $e^{-kJ}\ge e^{-J}n^{-\epsilon/2}$.
If $n$ is a later arrival and $B$ fails, every trial fails. The
\emph{unconditional} probability of this last event is at most
$\exp(-c n^{\epsilon/2}/\log n)$. We never condition the trials on
arrival at $n$. Jensen's inequality on $Z_n\ind_{B^c}$ now gives
\[
 S:=\sum_{n\ge1}\E_P Z_n^s<\infty.
\]

To pass to a positive field, expand $e^h=1+(e^h-1)$ at every contact.
Choosing the second term at $j$ contacts cuts the path into $j$
nonempty constrained blocks and one final constrained block, possibly
empty. Each block excludes its left endpoint and includes its right
endpoint, with $Z_0=1$. Regeneration gives the product of the block
masses at field zero times $(e^h-1)^j$. Apply subadditivity of the
$s$ power before averaging. Independence on disjoint intervals and
summation over all lengths give
\[
 \sum_{n\ge0}\E_P Z_n(h)^s\le(1+S)\sum_{j\ge0}[(e^h-1)^s S]^j.
\]
For small $h>0$ this is finite. Jensen gives $F_\beta(h)\le0$, so
$\Delta(\beta)\ge h$. This proves the equivalence in Theorem~\ref{shift}.

\subsection{The two thresholds}
Extinction persists as $\beta$ increases in $D$. Indeed, for $a<b$
in $D$, the graphs of $R_a$ and $R_b$ as functions of $\omega$ cross
once, with $R_b$ smaller on the left. Subtract a supporting line from
a convex test function at the common value. The remainder decreases
to that value and increases thereafter, so it is larger at $R_b$
than at $R_a$ in the weak sense on both sides. The line has the same
expectation for both rewards. Apply this comparison one site at a time
to $-\sqrt{W_n}$, convex in each reward separately. Thus
$\E\sqrt{W_n}$ is nonincreasing in $\beta$. The square roots have
bounded second moments, so this holds in the limit. The limit expectation
vanishes exactly at extinction. Changing finitely many positive rewards
changes all $W_n$ by bounded factors bounded away from zero, so extinction
is a tail event and has probability zero or one.

Positive shift implies extinction. Any extinction point $b$ without
shift satisfies $v(b)U=1$, so $b>0$ and $2b\in D$. Throughout $(b,2b)$
extinction persists and $v(t)U>1$, including when the variance is infinite.
Thus the two infima agree even if $D$ has a finite endpoint.

For \eqref{sibuya}, the binomial expansion gives
$K(n)=(\alpha/n)\prod_{j=1}^{n-1}(1-\alpha/j)$, so $n^{1+\alpha}K(n)$
tends to a positive constant by summability of the quadratic log errors.
As $\delta\downarrow0$, $U$ diverges by the renewal estimates in
Section~\ref{windows}. For signs the third centered moment is zero.
For Gaussian disorder $v=e^{\beta^2}-1$ and the third centered moment
is $(1+v)^3-3(1+v)+2=v^2(3+v)$. Thus Theorem~\ref{extinction} applies
with $C_0=4$ at both stated values for small $\delta$. Below equality
the second moment bound rules out extinction. At equality we have
extinction without shift, as asserted in Theorem~\ref{shift}.

\section{Recovering a bias and testing the critical point}\label{coinproof}

We prove Theorem~\ref{coins}. We work on positive times. The independent
initial sign has a law absolutely continuous with respect to a fair sign,
and equivalent to it for $|\theta|<1$. Section~\ref{horizon} with
$R_i=1+\theta Y_i$ gives either singularity or absolute continuity,
and in the latter case equivalence for $|\theta|<1$.

\subsection{One rule for all biases}
If $U=\infty$, Theorem~1.2 of \cite{LPP} gives a measurable estimator
for nonnegative biases. Indeed, the chain that jumps from zero to a fresh
gap minus one and otherwise counts down has return probabilities $u_n$.
We can set the initial sign to $+1$ in that estimator, since this sign
has positive probability at every nonnegative bias. In particular every
positive bias is singular to zero. If $U<\infty$, then $\theta_c>0$ by
the second moment estimate of Section~\ref{shiftproof}.

We use the coupling and increasing event of Levin, Pemantle and
Peres \cite[Proposition 3.3]{LPP}.
For $0<t\le1$, retain each sign independently with probability $t$,
replacing the others with independent fair signs. This kernel sends
$\mu_\theta$ to $\mu_{t\theta}$ and preserves $\mu_0$. It preserves
absolute continuity relative to $\mu_0$, so the set $H$ of singular
positive biases is an upper interval, possibly empty. If empty, return
$*$ everywhere, by symmetry. Otherwise $\inf H=\theta_c$.

First determine the sign. For $b\in H$, the likelihood $W_n(b)$
increases in each sign and tends to zero under $\mu_0$. Choose increasing
$n_j$ with $\mu_0(W_{n_j}(b)>2^{-j})\le2^{-j}$. The complementary
event has $\mu_b$-probability at most $2^{-j}$ by the density formula.
Thus eventual exceedance is an increasing event null under $\mu_0$
and certain under $\mu_b$. Take the union $B$ of these events over a
countable subset of $H$ with infimum $\theta_c$, including the infimum
if it belongs to $H$. Couple all biases by the same renewal and the
same uniform variables for the tosses. Then $B$ is certain throughout
$H$ and null at nonpositive biases. It is also null at every absolutely
continuous bias. Its reflection detects the negative singular biases.

If exactly one event occurs, reflect the record if necessary and remember
the sign. Under a singular bias the resulting record has law $\mu_b$
with $b=|\theta|$, since the sign decision is correct almost surely.
For infinite $U$ use the estimator above. For finite $U$, let $f_t(y)$
be the probability that the replacement kernel applied to $y$ gives a
record in $B$. This is Borel by integration. Since its expectation under
$\mu_b$ is $\ind_{\{tb\in H\}}$, it equals this indicator almost surely,
simultaneously for rational $t\in(0,1]$. Hence
\[
 \inf\{t\in\mathbb Q\cap(0,1]:f_t(y)=1\}=\theta_c/b.
\]
This includes the case when only $t=1$ succeeds. Divide $\theta_c$ by
the infimum and restore the sign, as we also do after estimation for
infinite $U$. Return $*$ for both or neither event and for any undefined
or invalid output. These Borel operations prove part~2.

\subsection{A renewal with two scales}
We want frequent runs of unit gaps without a large typical likelihood.
The runs drive the conditional moment to infinity. To control the
likelihood, we first choose geometric renewal probabilities that give
a contraction. A small power tail restores recurrence.

Fix $0<\theta<1$, $0<\alpha<1/2$, $\gamma=1-\alpha$ and
$q_0=1/\gamma$. Write $M(q)=\|1+\theta Y_1\|_{L^q(\mu_0)}$.
Strict H\"older interpolation between moments one and two gives
$M(q_0)<(1+\theta^2)^\alpha$, since $1-1/q_0=\alpha$ and the
factor takes two distinct positive values. By continuity choose
\[
 1<r<1+\theta^2,\qquad q_0<q<2,\qquad r^{-\alpha}<p<1/M(q).
\]
For small $0<\epsilon<1$ prescribe
\[
 u_n=(1-\epsilon)p^n+\epsilon(n+1)^{-\gamma},\qquad n\ge0.
\]
These are moments of a variable in $[0,1]$. For the second term use
$e^{-X}$, where $X$ has density
\[
 x^{\gamma-1}e^{-x}/\Gamma(\gamma),\qquad x>0.
\]
Thus $u_n/u_{n-1}$ is nondecreasing by Cauchy--Schwarz.
Define $K$ recursively by
\[
 u_n=\sum_{j=1}^n K(j)u_{n-j}.
\]
If earlier terms
$K(j)$ are nonnegative, for $n\ge2$ we have
\[
 \sum_{j<n,\,j\ge1} K(j)u_{n-j}
 \le\frac{u_n}{u_{n-1}}\sum_{j=1}^{n-1} K(j)u_{n-1-j}=u_n.
\]
Thus $K(n)\ge0$ by induction from $K(1)=u_1$. The generating function
identity
\[
 1-\sum_{n\ge1}K(n)z^n=\Bigl(\sum_{n\ge0}u_nz^n\Bigr)^{-1},\qquad 0<z<1,
\]
gives total mass one on letting $z\uparrow1$.

\subsection{The contraction survives the power tail}
Under fair tossing put $\eta_i=\theta Y_i$ and
$B_n=\E_\tau[\ind_{\{n\in\tau\}}\prod_{i\in\tau\cap[1,n)}(1+\eta_i)]$.
Expand the products and group terms by the last selected index.
Regeneration there gives
\[
 B_n=u_n+\sum_{i=1}^{n-1}u_{n-i}\eta_i B_i,\qquad
 W_n=1+\sum_{i=1}^n\eta_i B_i.
\]
Set $e_n=u_n-p^n$ and $g_n=e_n+\sum_{i=1}^{n-1}e_{n-i}\eta_i B_i$.
For a fixed horizon $N$ write $\|B\|^q=\sum_{n=1}^N\E_P|B_n|^q$,
and likewise for other sequences. We claim
\[
 \|g\|\le C\epsilon(1+\|B\|)
\]
uniformly in $N$ and $\epsilon$. Indeed, for $f(x)=|x|^q$,
$f(x+y)\le f(x)+f'(x)y+C_q|y|^q$. Integrate the derivative, which
is H\"older of order $q-1$ by concavity of $t^{q-1}$ on the positive
half-line and the triangle inequality across zero. Add the summands
of $g_n$ in order. The linear term has zero conditional mean since
$B_i$ depends only on earlier signs. Hence
\[
 \E_P|g_n|^q\le |e_n|^q+C_q\theta^q\sum_{i=1}^{n-1}|e_{n-i}|^q\E_P|B_i|^q.
\]
Sum over $n$ and use $\sum_{n\ge1}|e_n|^q=O(\epsilon^q)$ since $\gamma q>1$.

Now $A_n=B_n-g_n$ satisfies $A_1=p$ and
$A_{n+1}=p(1+\eta_n)A_n+p\eta_n g_n$. Independence of $Y_n$ from
$A_n$ and the triangle inequality give
\[
 \|A\|\le p+pM(q)\|A\|+p\theta\|g\|.
\]
Since $pM(q)<1$, we have $\|B\|\le C(1+\|g\|)$. For small enough
$\epsilon$ we can absorb the term proportional to $\epsilon\|B\|$,
uniformly in $N$. The same derivative estimate gives
$\E_P W_N^q\le1+C_q\theta^q\|B\|^q$. Thus the likelihood is uniformly
integrable and $\mu_\theta\sim\mu_0$.

\subsection{The conditional moment and the two endpoints}
Take $\epsilon$ small enough that $a=K(1)>r^{-\alpha}$. Then
$\alpha\log(ra)>-\gamma\log a$. Choose $0<2\xi<\alpha$ so this
remains true with $\alpha-2\xi$ on the left. For dyadic $N$ put
\[
 m=\lfloor N^{\alpha-\xi}\rfloor,\qquad
 l=\left\lfloor\frac{(\alpha-2\xi)\log N}{-\log a}\right\rfloor.
\]
The generating function at $z=e^{-1/N}$ gives
$1-\E_\tau z^{\tau_1}\le C N^{-\alpha}$ by summing $u_nz^n$ through $N$.
Thus $(1-e^{-1})\PP(\tau_m>N)\le1-\E_\tau z^{\tau_m}\le C N^{-\xi}$.
The chance that none of the $\lfloor m/l\rfloor$ disjoint groups of
$l$ gaps consists of unit gaps is at most $\exp(-cN^\xi/l)$.
Both bounds are summable over dyadic scales. Almost surely for all
large such $N$, a run starts at some $i\le N$ and ends by $N$.
An independent renewal hits $i$ and follows the run with probability
$u_i a^l\ge cN^{-\gamma}a^l$. Consequently
\[
 \E_{\tau'}r^{|\tau\cap\tau'|}\ge cN^{-\gamma}(ra)^l\longrightarrow\infty.
\]
This proves part~1.

Finally, $U\to p^2/(1-p^2)$ as $\epsilon\downarrow0$ by convergence
in $\ell^2$ on positive indices. Since $p>(1+\theta^2)^{-1/2}$,
we can also require $\theta^2 U>1$. At bias one,
$\|Z_1\|_{L^{q_0}(P)}=a2^\alpha>1$. This strict inequality persists
just below one. Lemma~\ref{scan} applies since $\rho=\alpha=1-1/q_0$.
Hence $0<\theta\le\theta_c<1$. If the critical law were singular,
Lemma~\ref{finite} at $q_0$ would give a strict moment inequality
at some finite length, since $\theta_c^2U>1$. By continuity on that
finite sign space and Lemma~\ref{scan}, singularity would hold below
$\theta_c$, a contradiction. Thus the critical law is equivalent to
fair tossing.

For the opposite example choose $\alpha$ close enough to $1/2$ from
below and use \eqref{sibuya} with $\delta=1-2\alpha$. Section~\ref{windows}
gives the same exponent $\gamma$ and $U>1$. Theorem~\ref{extinction}
gives singularity at $1/\sqrt U$, while smaller positive biases give
equivalence by the second moment bound. Thus this is the critical bias,
which proves part~3.

\section*{Acknowledgments}
Beyond, a research system operated by Nth Research Collective, provided
material assistance with the search for examples, the development and
checking of proofs, the literature search and the writing of this paper.
The author accepts full responsibility for all mathematical claims and
proofs. This preprint has not been peer reviewed.

\end{document}